\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx,booktabs,adjustbox,tabularx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\hypersetup{pdftitle={Unfiltered Transport in the Anderson Model: Diffusive Bounds, Single-Sample Recurrence, and Slope Nonconcentration},pdfauthor={Jiaxu Wen}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\RR}{\mathbb R}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\dmu}{\,d\mu_\omega}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Unfiltered Transport in the Anderson Model: Diffusive Bounds, Single-Sample Recurrence, and Slope Nonconcentration}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Version 1.6.0, 2 January 2027}
\begin{abstract}
Launch a particle at a single site of the Anderson model with independent uniform site potentials of half-width \(\lambda>0\) in dimension \(d\ge3\), with no energy filter. How much of its diffusive spreading is fixed across crystals, and how sample-dependent must an unfiltered diffusion slope be? We establish a unified framework combining two complementary fixed-disorder diffusive bounds with a nonconcentration theorem and sharp convergence criteria for the scaled second moment \(Z_\omega(t)=M_\omega(t)/t\). First, at sufficiently weak fixed positive disorder in \(d\ge3\), along any prescribed sequence \(t_n\to+\infty\), the probability mass in a deterministic diffusive shell has almost surely positive limsup and positive conditional mean liminf on every positive-probability disorder event. Second, for every fixed \(\lambda>0\) in every \(d\ge3\), with no spectral-type hypothesis, a uniform bound on the weighted resolvent and two-current Poisson integral yields \(\mathbb{E}M_\omega(t)\le C_{d,\lambda}|t|\) for all real times, an interval collar bound on output-resolved energy measures, and an almost-sure all-time trajectory bound \(M_\omega(t)=o_\omega(t\log^{3+\epsilon}(2+t))\) for every \(\epsilon>0\). Jointly at weak disorder, these bounds fix the upper logarithmic growth exponent of \(M_\omega(t)\) at one and force any sample slope limit to be finite and strictly positive. Third, in three dimensions at sufficiently weak fixed disorder, conditional on prescribed-time interior and exterior output laws (verified from enlarged-window heat and current limits and exterior strong dynamical localization) together with tightness (supplied unconditionally by the mean upper bound), we prove nonconcentration of \(Z_\omega(t)\): even deterministic centers selected afresh at each late time miss a positive fraction of samples, and one fixed nondegenerate closed interval lies in the support of every compactly supported weak subsequential limit of the laws of \(Z_\omega(t)\), while transport on the intermediate strip \(r_-\le|E|\le r_+\) remains unconstrained. Fourth, we establish an unconditional single-column resolvent criterion equivalent to prescribed-time convergence in probability (and in \(L^1\) or mean) of any output-projected slope, an unconditional finite-matrix Dirichlet-cube recurrence criterion governing all-time almost-sure convergence, and, under an explicit extra all-time interior output-law hypothesis, an exact reduction of the all-time limit problem to the residual strip. Nonconcentration excludes a deterministic late-time slope without establishing an all-time random limit; existence of the full single-sample diffusion slope in Simon's Problem~3 remains open.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{A point source in one crystal}

A packet with mean-square distance proportional to time can spread in two very different ways: a positive fraction can travel a distance of order \(\sqrt t\), or a fraction of order \(1/t\) can travel a distance of order \(t\). Averaging over crystals introduces a second ambiguity, because the realizations responsible for a lower bound may change with time. Even once single-sample diffusive scaling is bounded from above and below, a third physical question arises: how sample-dependent is an unfiltered diffusion slope? In a \emph{single} crystal with no energy selection at the source, can one deterministic late-time slope describe almost all realizations, or must the scaled second moment spread across a nondegenerate range of values?

For the Anderson model~\cite{Anderson}, Simon's Problem~3 asks for linear growth of the second moment at disorder strengths with absolutely continuous (a.c.) spectrum~\cite{Simon}. We study its single-sample formulation. On \(\HH=\ell^2(\mathbb Z^d)\), set
\begin{equation}
 (H_\omega\psi)(x)=-\!\sum_{|y-x|_1=1}\psi(y)+\lambda\omega_x\psi(x),
 \label{model}
\end{equation}
where the \(\omega_x\) are independent and uniform on \([-1,1]\). Write \(\PP,\EE\) for disorder probability and expectation. We set the lattice spacing, hopping magnitude and \(\hbar\) to one. The box width in Simon's notation is \(2\lambda\). A checkerboard sign reverses the hopping; a constant energy shift adds only a phase. Reality of \(H=H_\omega\) makes the site probabilities even in time. Write \(U_t=e^{-itH}\) and
\begin{align}
 p_t(x)&=|\langle\delta_x,U_t\delta_0\rangle|^2,\nonumber\\
 M_\omega(t)&=\sum_x |x|^2p_t(x),\qquad Z_\omega(t)=M_\omega(t)/t .\label{moment}
\end{align}
Here \(|x|\) is Euclidean. Subtracting the moving centroid as in Ref.~\cite{N1} would remove its squared displacement from \(M_\omega\). For each \(d\ge3\) and fixed \(\lambda>0\) with almost surely nonempty a.c. spectrum, does \(Z_\omega(t)\) have an almost surely positive finite limit as real \(t\to\infty\), and if so, can that limit be deterministic? Because the unfiltered source \(\delta_0\) retains the random local spectral weights of all energies, any sample-independent slope would require non-trivial cancellation across bands.

Define the mass in a shell by
\begin{equation}
 S_\omega(t;c,C)=\sum_{c\sqrt t\le |x|_\infty\le C\sqrt t}p_t(x).
 \label{shell}
\end{equation}
\begin{theorem}[Unfiltered point source]\label{th:main}
For each \(d\ge3\) and each sufficiently small fixed \(\lambda>0\) there are deterministic \(0<c<C<\infty\) such that for each deterministic sequence \(t_n\to+\infty\),
\begin{equation}
 \PP\!\left(\limsup_{n\to\infty} S_\omega(t_n;c,C)>0\right)=1 .\label{limsup}
\end{equation}
In particular \(\limsup_n Z_\omega(t_n)>0\) almost surely. For every fixed disorder event \(D\) with \(\PP(D)>0\),
\begin{equation}
 \liminf_{t\to\infty}\EE[S_\omega(t;c,C)\mid D]>0 .\label{conditional}
\end{equation}
\end{theorem}

The shell supplies at least \(c^2S_\omega\) to \(Z_\omega\). On a subsequence this contribution stays above a positive sample-dependent number, even if more distant tails dominate the moment. The radii are common to all schedules. The probability-one set and the successful subsequence can depend on the schedule. In particular Eq.~\eqref{limsup} rules out convergence to zero, while leaving room for a zero sample liminf. Theorem~\ref{th:main}, the rank-one transfer argument of Sec.~\ref{sec:proof}, and the fixed-band conditional three-dimensional lower bound in Sec.~\ref{sec:slope} were established in Ref.~\cite{Previous}; Theorem~\ref{th:upper} and Corollary~\ref{cor:joint} below were established in the immediately preceding edition~\cite{Previous15}. We first recall those fixed-disorder bounds and then establish nonconcentration of \(Z_\omega(t)\) together with resolvent and finite-matrix convergence criteria.

Write \(G_s=(H-E-is)^{-1}\) for \(E\in\RR\) and \(s>0\), and set
\begin{equation}
 Q_2(E,s)=s\sum_x(1+|x|_\infty)^2\EE|G_s(x,0)|^2 .
 \label{Q2}
\end{equation}
The almost-sure spectrum of Eq.~\eqref{model} is \(\Sigma=[-2d-\lambda,2d+\lambda]\), by the operator norm bound and cutoff plane waves on arbitrarily large near-constant cubes.

\begin{theorem}[Unfiltered diffusive upper bound]\label{th:upper}
For each fixed integer \(d\ge3\) and each fixed positive box half-width \(\lambda>0\), with no spectral-type hypothesis, there exists \(C_{d,\lambda}<\infty\) such that
\begin{align}
 &\sup_{E\in\RR,\ 0<s\le1} s\,Q_2(E,s)<\infty,
 \label{resolvent-bound}\\
 &\EE M_\omega(t)\le C_{d,\lambda}|t|\qquad(t\in\RR),
 \label{mean-upper}\\
 &M_\omega(t)=o_\omega\big(t\log^{3+\epsilon}(2+t)\big)
  \quad(t\to+\infty)
 \label{as-upper}
\end{align}
for every \(\epsilon>0\), where Eq.~\eqref{as-upper} holds simultaneously for all \(\epsilon>0\) on a single probability-one event depending at most on \((d,\lambda)\).
\end{theorem}

Simon's earlier Problem~12B~\cite{SimonEarly} asks for a linear upper bound on the disorder mean. Equation~\eqref{mean-upper} gives this bound for the independent uniform box law in every dimension $d\ge3$ at every fixed positive half-width. Theorem~\ref{th:upper} requires neither weak disorder nor a priori knowledge of the spectral type, makes no assertion that \(Z_\omega(t)\) converges, and is independent of the conditional three-dimensional lower bound discussed in Sec.~\ref{sec:slope}. In particular, Eq.~\eqref{mean-upper} excludes even an unbounded slowly growing multiplier of \(t\) in the disorder mean at every real time, without time averaging, while Eq.~\eqref{as-upper} bounds the upper transport exponent \(\limsup_{t\to\infty}\log(1+M_\omega(t))/(2\log t)\le1/2\). By Fatou's lemma, Eq.~\eqref{mean-upper} also yields \(\EE\liminf_{n\to\infty}Z_\omega(t_n)\le C_{d,\lambda}\) along any prescribed divergent sequence, ruling out divergence to infinity. Among prior upper bounds at fixed positive disorder, Henriksson~\cite{H}, Corollary~13, Eq.~(4.10), obtained a linear mean upper bound for a smooth energy-filtered packet in \(I_d\) at sufficiently small \(\lambda>0\), while Bassett's Theorem~II~\cite{B} gave the unfiltered almost-sure sub-ballistic bound \(M_\omega(t)=o(t^2)\). Theorem~\ref{th:upper} removes both the energy filter and the weak-disorder restriction and gives a diffusive upper bound on the unfiltered mean.

Combining the conditional lower bound Eq.~\eqref{conditional} of Theorem~\ref{th:main} with the unconditional mean and all-time upper bounds of Theorem~\ref{th:upper} rules out a separation between the times at which diffusive shell mass appears and the times at which the unfiltered second moment remains controlled.

\begin{corollary}[Simultaneous shell mass and moment control]\label{cor:joint}
Fix \(d\ge3\), a sufficiently small fixed positive box half-width \(\lambda>0\) as in Theorem~\ref{th:main}, and its deterministic shell radii \(0<c<C<\infty\). Fix any deterministic sequence \(t_n\to+\infty\) of positive times, and write \(S_n=S_\omega(t_n;c,C)\) and \(Z_n=Z_\omega(t_n)=M_\omega(t_n)/t_n\). Almost surely there exists a finite integer \(j\ge1\) such that
\begin{equation}
 \limsup_{L\to\infty}\frac1L
 \#\{n\le L:S_n\ge 1/j,\ Z_n\le j\}>0 .
 \label{joint-density}
\end{equation}
On those same indices \(c^2/j\le Z_n\le j\). Moreover,
\begin{align}
 &0<\liminf_{t\to\infty}\EE Z_\omega(t)
   \le\limsup_{t\to\infty}\EE Z_\omega(t)<\infty,
 \label{mean-two-sided}\\
 &\limsup_{n\to\infty}
   \frac{\log(1+M_\omega(t_n))}{\log t_n}=1
   \qquad\text{a.s.},
 \label{unfiltered-exp}
\end{align}
and if a sample limit \(\lim_{t\to\infty}Z_\omega(t)\) exists, it must be finite and strictly positive almost surely on the event where it exists.
\end{corollary}

In Corollary~\ref{cor:joint}, the integer \(j\) and the probability-one event may depend on the prescribed schedule \(\{t_n\}\); upper density refers to observation indices rather than a lower density in physical time, and no independence in time is used. Existence of the sample limit remains open.

\paragraph{Proof of Corollary~\ref{cor:joint}.} Let \(D\) be the measurable event on which the upper density in Eq.~\eqref{joint-density} vanishes for every integer \(j\ge1\), and suppose \(\PP(D)>0\). By Eq.~\eqref{conditional}, \(\delta_D:=\liminf_{n\to\infty}\EE[S_n\mid D]>0\), while Eq.~\eqref{mean-upper} gives \(\EE Z_n\le K:=C_{d,\lambda}\) uniformly in \(n\). Since \(0\le S_n\le1\), we have \(\PP(S_n\ge 1/j\mid D)\ge\EE[S_n\mid D]-1/j\), and Markov's inequality yields \(\PP(Z_n>j\mid D)\le K/(j\,\PP(D))\). Thus
\begin{align}
 &\PP(S_n\ge 1/j,\ Z_n\le j\mid D)\nonumber\\
 &\qquad\ge \EE[S_n\mid D]-\frac1j-\frac{K}{j\,\PP(D)} .
 \label{joint-markov}
\end{align}
For a sufficiently large fixed integer \(j\), the right-hand side of Eq.~\eqref{joint-markov} is eventually bounded below by a positive constant, so the Ces\`aro averages of \(\PP(S_n\ge 1/j,\ Z_n\le j\mid D)\) have positive liminf. On \(D\), however, the sample averages \(\frac1L\sum_{n=1}^L\one_{\{S_n\ge 1/j,\ Z_n\le j\}}\) lie in \([0,1]\) and converge pointwise to zero, contradicting bounded convergence under \(\PP(\cdot\mid D)\). Hence \(\PP(D)=0\).

On every index counted in Eq.~\eqref{joint-density}, \(c^2/j\le c^2S_n\le Z_n\le j\). Taking \(D\) to be the whole probability space in Eq.~\eqref{conditional} gives \(\liminf_{t\to\infty}\EE Z_\omega(t)>0\), while Eq.~\eqref{mean-upper} gives \(\limsup_{t\to\infty}\EE Z_\omega(t)\le C_{d,\lambda}\), proving Eq.~\eqref{mean-two-sided}. Combining \(M_\omega(t_n)\ge (c^2/j)t_n\) along infinitely many \(n\) with the all-time upper bound Eq.~\eqref{as-upper} yields Eq.~\eqref{unfiltered-exp} (and hence also \(\limsup_{t\to\infty}\log(1+M_\omega(t))/\log t=1\) a.s.). Finally, applying Eq.~\eqref{joint-density} to a fixed sequence such as \(t_n=n\), any sample limit \(\lim_{t\to\infty}Z_\omega(t)\) on this full-probability set must lie in \([c^2/j,j]\subset(0,\infty)\).\hfill\(\square\)

Theorems~\ref{th:main} and~\ref{th:upper} and Corollary~\ref{cor:joint} pin down the diffusive scale of the unfiltered point source, leaving open whether \(Z_\omega(t)\) concentrates near a deterministic value at late times. To separate mobile and localized energies without losing interference cross terms, we resolve energy \emph{after} displacement. Let \(X_j\) multiply by \(x_j\), write \(P_H(\cdot)\) for the spectral projection of \(H\), \(\mu_{x,\omega}(B)=\langle\delta_x,P_H(B)\delta_x\rangle\) for the site spectral measure (with \(\mu_\omega=\mu_{0,\omega}\)), and define the displacement cocycle and output energy measure
\begin{align}
 Y_j(t)&=U_t^*X_jU_t-X_j,\nonumber\\
 \nu_{t,x}^\omega(B)&=\frac1t\sum_{j=1}^d\|P_H(B)Y_j(t)\delta_x\|^2,
 \label{output-def}
\end{align}
with \(\nu_t^\omega=\nu_{t,0}^\omega\). Since \(U_tP_H(B)Y_j(t)\delta_x=P_H(B)(X_j-x_j)U_t\delta_x\), orthogonality makes \(\nu_{t,x}^\omega\) an additive nonnegative Borel measure on \(\Sigma\) with total mass \(\nu_t^\omega(\Sigma)=Z_\omega(t)\).

Specializing now to dimension \(d=3\) (where \(\Sigma=[-6-\lambda,6+\lambda]\)), fix open interior and exterior sets \(I=(-r_-,r_-)\) and \(O^\circ=\{|E|>r_+\}\) in \(\RR\). We consider the minimal prescribed-time local laws: \(0<r_--6<r_+-6<3c_*\lambda^2\) for a fixed constant \(c_*>0\), \(D\) is continuous and strictly positive on a neighborhood of \(\bar I\), and for each fixed site \(x\in\mathbb Z^3\) and real smooth test \(\varphi\) compactly supported in the indicated open set,
\begin{equation}
\begin{gathered} \int\varphi\,d\nu_{t,x}^\omega
 \xrightarrow[t\to\infty]{\PP}\\
 \begin{cases}
  \displaystyle\int\varphi(E)\,6D(E)\,d\mu_{x,\omega}(E),
   &\operatorname{supp}\varphi\subset I,\\
  0,&\operatorname{supp}\varphi\subset O^\circ .
 \end{cases}\end{gathered}
 \label{local-laws}
\end{equation}
By translation covariance it suffices to verify Eq.~\eqref{local-laws} at \(x=0\). Notice that Eq.~\eqref{local-laws} imposes \emph{no} condition whatsoever on the closed intermediate strip \(F_{\rm cl}=\{r_-\le |E|\le r_+\}\). The decisive obstacle to proving sample dependence of \(Z_\omega(t)\) is possible compensation: realizations with different interior weights \(6\int_I D\,d\mu_\omega\) could in principle adjust their unknown strip outputs \(\nu_t^\omega(F_{\rm cl})\) so that the total \(Z_\omega(t)\) concentrates near one deterministic number. The next theorem rules out such compensation completely.

\begin{theorem}[Nonconcentration of the unfiltered slope]\label{th:nonconc}
In dimension \(d=3\), for sufficiently small fixed \(\lambda>0\), assume the prescribed-time interior and exterior output laws Eq.~\eqref{local-laws} (with \(0<r_--6<r_+-6<3c_*\lambda^2\) and \(D\) continuous and strictly positive on a neighborhood of \(\bar I\)) and tightness of the family \(\{Z_\omega(t)\}_{t\ge1}\). Then there exist constants \(\delta_*,p_*>0\) (depending at most on \(\lambda\) and the input parameters) such that
\begin{equation}
 \liminf_{t\to\infty}\,\inf_{c\in\RR}
  \PP\big\{|Z_\omega(t)-c|>\delta_*\big\}\ge p_* .
 \label{nonconc}
\end{equation}
More strongly, there is a single fixed nondegenerate closed interval \(J_*\subset[0,\infty)\) that lies in the support of every compactly supported weak subsequential limit of the laws of \(Z_\omega(t)\) as \(t\to\infty\).
\end{theorem}

Equation~\eqref{nonconc} holds at deterministic times and excludes even deterministic centers \(c=c_t\) selected afresh at each late time, yet it does \emph{not} establish existence of an all-time random limit \(Z_\infty(\omega)\); the single-sample version of Simon's Problem~3 remains open, and any such limit must vary between samples. Retaining the compact-support qualification in the second assertion reflects the finite total-variation bound used in transferring typical-sample laws to deterministic test Hamiltonians (Sec.~\ref{sec:nonconc}). At sufficiently weak fixed disorder in \(d=3\), tightness is supplied unconditionally by Theorem~\ref{th:upper}, while the minimal local laws Eq.~\eqref{local-laws} are verified in Sec.~\ref{sec:nonconc} from the enlarged-window heat and current estimates and exterior strong dynamical localization of Ref.~\cite{Transport38}. In Sec.~\ref{sec:slope} we pair Theorem~\ref{th:nonconc} with two structural criteria for the remaining convergence question: an unconditional single-column resolvent test for prescribed-time convergence (Proposition~\ref{prop:column}), an unconditional finite-matrix Dirichlet-cube recurrence criterion for all real times (Proposition~\ref{prop:recurrence}), and a conditional reduction of the all-time problem to the residual strip under an explicit all-time interior hypothesis (Proposition~\ref{prop:reduction}).

\begin{figure*}[t]
\centering
\includegraphics[width=178mm]{assets/Figure_1.pdf}
\caption{\textbf{Spatial and temporal resolution.} (a) A detector covering the shell in Eq.~\eqref{input} (dark) and tapering to zero at the dashed boundaries. Here \(b=2a\) illustrates the geometry and \(t_0>0\) is arbitrary. The dotted line marks \(4t_0\). (b) At this and every other positive time the same rescaling gives the amplitude mask \(m\) (dashed) and the probability weight \(m^2\) (solid). (c) An independent-block example, separate from the lattice dynamics. A dip has probability \(1/n\) on block \(n\) (circles), but probability \(n/(2n-1)\) of occurring at least once on blocks \(n,\ldots,2n-1\) (squares). The dashed line marks \(1/2\).}
\label{fig:detector}
\end{figure*}

\section{Two fixed-disorder inputs}\label{sec:inputs}

Weak-coupling limits for the lattice model~\cite{ESY,F} follow the particle past the collision time as \(\lambda\) decreases. Here \(\lambda\) is fixed before sending \(t\) to infinity. Two results for the \emph{same} box law and energy interval supply the inputs to Theorem~\ref{th:main}.

\paragraph{Spectral input [S].} Theorem~1.1 of Ref.~\cite{S} gives a fixed \(e_2\in(0,1/100)\) and the interval
\begin{equation}
 I_d=\begin{cases}
 -6+(e_2/2,e_2),&d=3,\\
 -2d+(1/200,1/100),&d\ge4 .
 \end{cases}\label{window}
\end{equation}
Almost surely \(I_d\subset\sigma(H)\) and \(\one_{I_d}(H)\HH\) is purely a.c.

\paragraph{Transport input [G].} Take a fixed real nonzero \(g\in C_c^\infty(I_d)\). By Goel's Theorem~1.2(2)~\cite{G}, there exist \(0<a<b<\infty\) and \(p>0\) such that at every sufficiently large deterministic time
\begin{equation}
 \EE\!\sum_{a\sqrt t\le |x|_\infty\le b\sqrt t}
 |(U_t g(H)\delta_0)(x)|^2\ge p .\label{input}
\end{equation}
We use the smaller of the two weak-disorder thresholds and absorb the positive mean launch mass \(\EE\|g(H)\delta_0\|^2\) into \(p\). This is the fixed-coupling part of Ref.~\cite{G}; its Theorem~1.1 takes \(\lambda\) to zero.

Bassett's Theorem~III~\cite{B} already gives a shell lower bound in the disorder average for the unfiltered source. Goel's Corollary~6.1~\cite{G} and Henriksson's Corollary~13~\cite{H} give lower bounds on the mean unfiltered second moment. The advantage of Eq.~\eqref{input} is that its packet is confined to a subspace on which changing a single potential admits a scattering comparison. We use this comparison to decide whether vanishing can occur on a set of samples of positive probability.

\section{From one site to the full band}\label{sec:proof}

Fix positive times \(t_n\to\infty\) and deterministic multiplication operators \(B_n\) with \(\|B_n\|\le1\) and
\begin{equation}
 \epsilon_n=\sup_{|x-y|_1=1}|B_n(x)-B_n(y)|\longrightarrow0 .\label{mask}
\end{equation}
For a fixed Borel set \(I\), let \(P=P_{\ac}(H)\) and \(Q=P\one_I(H)\).

\begin{proposition}[Transfer of vanishing]\label{th:transfer}
For any \(\lambda>0\) in Eq.~\eqref{model}, the events
\begin{align}
 \mathcal A&=\{\|B_nU_{t_n}Q\delta_0\|\to0\},\nonumber\\
 \mathcal B&=\{B_nU_{t_n}Q\to0\ \text{strongly}\}
 \label{events}
\end{align}
agree up to null sets and have probability zero or one. If for some bounded Borel \(g\)
\begin{equation}
 \limsup_n\EE\|B_nU_{t_n}g(H)Q\delta_0\|^2>0,\label{mean}
\end{equation}
then almost surely \(\limsup_n\|B_nU_{t_n}\delta_0\|^2>0\).
\end{proposition}

\paragraph{Separating energies.} In a fixed sample the vectors invisible to the detector form the closed linear space
\begin{equation}
 \LL(H)=\{\psi:\|B_n U_{t_n}\psi\|\to0\} .\label{space}
\end{equation}
Closedness uses the uniform norm bound. The row and column sums give \(\|[B_n,H]\|\le2d\epsilon_n\), since the diagonal part commutes. Thus \(H\LL(H)\subset\LL(H)\). Bounded self-adjointness makes this space reducing: it is invariant under every bounded Borel function of \(H\), including \(Q\) (Appendix~\ref{app:scatter}). If the full packet vanishes in the detector, so does its a.c. band projection. This implication controls destructive interference: a cancellation that persists along the entire sequence has to survive projection onto each energy band.

\paragraph{Changing a single potential.} At site \(y\), write \(H'=H+\beta|\delta_y\rangle\langle\delta_y|\) with \(\beta\ne0\), and use primes for the corresponding operators. By Kato--Rosenblum scattering theory~\cite{Kato,Rosenblum,K},
\begin{equation}
 W=\operatorname*{s-lim}_{t\to+\infty} e^{itH}e^{-itH'}P'
\end{equation}
intertwines the a.c. restrictions. For \(\psi\in P'\HH\), \(\|U_tW\psi-U'_t\psi\|\to0\). Consequently \(W\) takes \(\LL(H')\cap P'\HH\) into \(\LL(H)\) on the \emph{same} schedule. Define
\begin{align}
 G'_{y0}(z)&=\langle\delta_y,(H'-z)^{-1}\delta_0\rangle,\nonumber\\
 \gamma(E)&=G'_{y0}(E+i0).
\end{align}
The identity that isolates a new source is
\begin{equation}
 WQ'\delta_0=Q\delta_0-\beta\,\gamma(H)Q\delta_y .\label{rankone}
\end{equation}
Here \(\gamma(H)\) is a spectral multiplier on the indicated vector. Appendix~\ref{app:scatter} derives Eq.~\eqref{rankone} with the \emph{full} primed resolvent and proves that \(\gamma\) is finite and nonzero Lebesgue almost everywhere. The shortest-path argument for nonvanishing also enters the spectral comparison of Refs.~\cite{JL,S}.

\paragraph{From one site to the lattice.} Fix \(y\ne0\). Let \(a_y\) be the conditional probability of \(\mathcal A\) given all potentials off \(y\). Since \(\PP(\mathcal A\cap\{a_y=0\})=\EE[a_y\one_{\{a_y=0\}}]=0\), almost every sample in \(\mathcal A\) lies in a positive section. The conditional law is nonatomic. Choose a different \(\omega'_y\) in that section and take \(\beta=\lambda(\omega'_y-\omega_y)\). Both \(Q\delta_0\) and \(WQ'\delta_0\) lie in \(\LL(H)\). Subtracting them shows that \(\gamma(H)Q\delta_y\) lies there too. Apply the bounded multipliers
\begin{equation}
 f_k(E)=\one_{\{1/k\le |\gamma|\le k\}}(E)/\gamma(E),\label{inverse}
\end{equation}
set to zero off the indicated sets. The spectral measure of \(Q\delta_y\) is a.c., so closedness gives \(Q\delta_y\in\LL(H)\). Intersect over the countable lattice. Uniform boundedness extends convergence from the site basis to \(\HH\), proving \(\mathcal A=\mathcal B\) modulo null sets.

Translation by \(z\) conjugates the dynamics and spectral projections and changes the mask by at most \(|z|_1\epsilon_n\) in norm. Thus \(\mathcal B\) is invariant under translations. Ergodicity gives the zero-one law. On \(\mathcal B\) the vector in Eq.~\eqref{mean} vanishes in the limit, so dominated convergence excludes probability one under that hypothesis. Finally \(\delta_0\in\LL(H)\) would imply \(Q\delta_0\in\LL(H)\), proving the last assertion of Proposition~\ref{th:transfer}.

\paragraph{Proof of Theorem~\ref{th:main}.} Choose a piecewise linear \(0\le m\le1\) equal to one on \([a,b]\) and zero outside \([a/2,2b]\), with linear ramps. Set
\begin{equation}
 B_n(x)=m(|x|_\infty/\sqrt{t_n}),\qquad c=a/2,\quad C=2b .
\end{equation}
Then \(\epsilon_n\le\operatorname{Lip}(m)/\sqrt{t_n}\). The core of this detector sees all the mass in Eq.~\eqref{input} [Fig.~\ref{fig:detector}(a),(b)]. With \(I=I_d\), spectral purity gives \(g(H)Q=g(H)\). Hence Eq.~\eqref{mean} holds. The unfiltered squared norm is bounded above by \(S_\omega(t_n;c,C)\), which proves Eq.~\eqref{limsup}. If Eq.~\eqref{conditional} failed, one could choose deterministic times tending to infinity with summable conditional expectations. The shell mass would tend to zero almost surely on \(D\), contradicting Eq.~\eqref{limsup}.\hfill\(\square\)

\section{Screening the current and band edges}\label{sec:screen}

We now outline the proof of the uniform resolvent bound Eq.~\eqref{resolvent-bound} of Theorem~\ref{th:upper}; complete technical proofs appear in the Supplement, Part~II, Eqs.~(2)--(20a), and Sec.~4 on band edges. Switch to positive adjacency on \(\mathbb Z^d\) via the checkerboard unitary, which preserves \(|G_s(x,0)|^2\) and \(M_\omega(t)\), and approximate by positive-adjacency tori of odd side \(b_N=3^N\). At fixed positive physical absorption \(s\), attach a physical port \(\sqrt s\,\delta_x\) to every site, alongside rare auxiliary cell ports assembled into a real-column matrix \(Y\). The finite-volume port resolvent and scattering matrix are \(\mathcal G=(H^\#-E-iYY^\top)^{-1}\) and \(S=I+2iY^\top\mathcal G Y\) (\(S^\top=S\), \(S^*S=I\)), where \(H^\#\) includes any modified reference potentials at auxiliary roots. For vector position data \(f\) repeated across ports at each site, the scattering energy is \(\mathcal Q_S(f)=\frac12\sum_{a,j}|S_{ja}|^2|f_j-f_a|^2\); when only the physical ports \(\sqrt s\,\delta_x\) remain on the unmodified lattice, the energy per site equals \(2s^2\sum_x|x|^2\EE|G_s(x,0)|^2\) in the infinite-volume limit.

\paragraph{Planar origins versus the high-dimensional mechanism.} The real-symmetric scattering algebra, signed resonant profile, phase variation, hierarchical thinning, and initial screening originate in the two-dimensional pure-point proof of Ref.~\cite{P}, Secs.~3.1--3.2, Lemma~3.4, Proposition~5.1 and Secs.~6--8. Five structural changes separate the present \(d\ge3\) argument from Ref.~\cite{P}. First, the planar annulus argument for vanishing capacity is absent: in \(d=3\), the least radial Dirichlet energy for a unit potential drop across radii \(R\) and \(LR\) is \(4\pi R/(1-1/L)\) by Cauchy--Schwarz with weight \(r^2\), which grows with \(R\) rather than vanishing. Rather than driving the scattering energy to zero, we keep it uniformly bounded per unit volume as \(s\downarrow0\). Second, Ref.~\cite{P} treated planar corner triples with at most one unobserved direction each, using conditional boxes and a potential-dependent auxiliary absorption. In \(d\ge3\), cube corners lose many directions simultaneously—even a three-face intersection loses three—so the local inverse bound must handle arbitrary codimension without conditioning the box potentials near their endpoints. Third, the physical absorption \(s\) stays constant across all sites, and every auxiliary cell port is closed at fixed \(s>0\). Fourth, the screening net, corner traversal, and multiscale band-crossing estimates are formulated in arbitrary dimension \(d\ge3\). Fifth, because the resonant carrier requires a strict margin inside the open interval \((-2d-\lambda,2d+\lambda)\), the band edges \(\pm(2d+\lambda)\) are treated separately by a depleted-graph fractional-moment argument.

\paragraph{Corner estimates relative to same-source transmitted mass.} Closing an auxiliary port \(a\) of strength \(\sigma\) and reference potential \(c(v)\) by restoring a hidden physical potential \(c(v)+\delta\) adds a rank-one update to the reduced scattering matrix. With a cutoff-Cauchy hidden law for \(\delta\) of width \(\sigma\), the expected increase in \(\mathcal Q_S(f)\) is bounded by \(2|\mu|\sum_j|S_{ja}|^2|f_j-f_a|^2\), where \(\mu=\EE_\delta\gamma\) satisfies \(|\mu|\le C\), sharpened to \(C\epsilon\) whenever the diagonal response \(|g|=\sigma|\mathcal G_{00}|\) exceeds \(\epsilon\) (Supplement, Part~II, Eq.~(12), using the cutoff-Cauchy calculation of Ref.~\cite{P}, Sec.~3). Because an exterior source \(j\) may lie arbitrarily far from the cell, the closing error must be charged to the actual transmission \(|S_{ja}|^2\) from that \emph{same} source \(j\), rather than bounded by an unweighted probability. Indeed, a tiny slice in potential space can carry order-one incident weight from an exterior source, as demonstrated by the two-site concentrated-weight example in Supplement, Part~II, following Eq.~(10b).

To obtain this weighted comparison even at high-codimension corners, start inside a centered tile of odd side \(b_l=3^l\) with the max-norm cube of radius \(L-1\), where \(L=(b_l-1)/2-4\), and enlarge it by \emph{one nearest-neighbor step} to form \(V\). Let \(Z\) be the added boundary shell, \(B_0\) the next shell outside \(V\), \(J=V\setminus\{0\}\), \(M\) the adjacency matrix from \(B_0\) to \(J\), and \(P\) the orthogonal projection onto \((\ker M)^\perp\) on \(B_0\). Each boundary site of the \((L-1)\)-cube with \(k\) outward directions forms a local group whose \(k\) rows of \(M\) have Gram matrix \((k-1)I+\mathbf1\mathbf1^\top\) and disjoint columns across groups, losing \(\binom{k}{2}\) dimensions in the kernel. Hence \(1\le\sigma_{\min}(M|_{\operatorname{ran}P})\le\|M\|\le 2d\), and \(P\) admits an orthonormal basis of local support at most \(d(d+1)/2\) (and \(M^\top M\ge P\) even allows tests of support at most \(d\)).

Eliminating the exterior of \(V\) up to \(B_0\) yields a complex symmetric boundary matrix \(D=D_0+\operatorname{diag}v_{B_0}\) with \(-\Im D_0\ge sI>0\) and an exterior source column \(k\) that are completely independent of the untouched box potentials \(v_{B_0}\). Define \(G=(D-iP)^{-1}\), the transmitted weight \(W=\|PGk\|^2\), and \(F=(D-i\eta P)^{-1}\) for \(0<\eta\le1\). For any real unit vector \(b\in\operatorname{ran}P\) supported on a set \(J_0\subset B_0\) of at most \(m\) sites, averaging solely over \(v_{J_0}\) gives the local transmission-weighted estimate (Supplement, Part~II, Eq.~(2))
\begin{equation}
 \EE_{J_0}\!\left[W\,\one_{\{\eta\Im(b^\top Fb)\ge\beta\}}\right]
 \le C\beta^{-C}\eta^c\,\EE_{J_0} W ,
 \label{local-inv}
\end{equation}
with \(C,c>0\) depending only on \(m,\lambda\) (explicitly \(C\beta^{-(6m+4)}\eta^{1/5}\) in Supplement, Part~II, Eq.~(10a)), independent of the exterior dimension or \(\|D^{-1}\|\). The proof of Eq.~\eqref{local-inv} has three steps (Supplement, Part~II, Eqs.~(3)--(10b)): (i) introducing adaptive auxiliary dampings \(t_j\in[0,1]\) on \(J_0\), logarithmic variation bounds for \(a_j=\sqrt{t_j}\|PG_t e_j\|\) produce an active subset \(R\subset J_0\) on which every coordinate transmits (\(a_j\ge\delta=c'_m\beta\)) at adaptively selected scales \(t_j\); (ii) on scaled potential rectangles around such a witness, multiplying \(PG(x)k\) by \(\det(I+KL)\) yields a multi-affine polynomial whose value and first derivatives at \(x=-i\mathbf1\) bound \(\int W\) from below while controlling short-linewidth slices from above, giving a power-law relative-volume estimate for \(W\); and (iii) in log-damping coordinates \(y_j=\log t_j\), the map \(p_j(y)=\Im K_{jj}\in[0,1]\) has symmetric Jacobian \((\partial_{y_l}p_j)_{jl}\succeq\operatorname{diag}(a_j^2)\) (strictly positive definite by background dissipation), so injectivity into \([0,1]^{|R|}\) packs all active scales into finite log volume \((4/\delta)^{2|R|}\). Conditioning off each local basis support and summing Eq.~\eqref{local-inv} over the \(n=O_d(L^{d-1})\) interface basis vectors yields (Supplement, Part~II, Eq.~(10))
\begin{equation}
 \EE\!\left[W\,\one_{\{\|PD^{-1}P\|>\eta^{-1}\}}\right]
 \le C n^C \eta^c\,\EE W .
 \label{interface-inv}
\end{equation}

On the interior \(V\), a signed carrier \(\psi_x\) decaying as \(e^{-\nu|x|_\infty}\) (with \(\epsilon=e^{-\nu L}\), \(\sigma=\epsilon^2\)) defines base potentials \(v^0\) inside the box, perturbed by a collective shift \(r\one_{Z^+}\) on \(Z\) and its inner neighbors \(Z^+\) together with small site jitters \(\xi\), yielding the calibrated root potential \(c(v)\) (Supplement, Part~II, Eq.~(11)). By Eq.~\eqref{interface-inv}, the Schur complement \(\widehat D\) on \(\operatorname{ran}P\) obeys \(\|\widehat D^{-1}\|\le\operatorname{pol}(L)\) on a set carrying at least half of \(\EE_{B_0}W\). Phase integration in \(r\) then controls the boundary Schur complement \(\mathcal B=\widehat D-M^\top A^{-1}M\) and propagates a \(\operatorname{pol}(L)^{-1}\sqrt W\) signal onto \(Z^+\). Moving inward off \(Z\) and decreasing maximal coordinates, a graph-connectivity argument on the inverse \(\Gamma\) yields a loop-erased path of \(O_d(\log L)\) strong resolvent edges through any corner into the jitter shell (depth \(\lfloor D_2\log L\rfloor\)), where sequential exposure of path jitters produces \(|S_{ja}|^2\ge e^{-C(\log L)^2}W\) with probability \(4^{-O_d(1+\log L)}\). Meanwhile, phase integration of the determinant in \(r\) bounds the small-response set \(\{|g|\le\epsilon\}\) by \(\operatorname{pol}(L)\epsilon\). Together, uniformly for \(0<s\le e^{-c_*L}\) (\(c_*>2\nu\)), the cell branch law satisfies (Supplement, Part~II, Eq.~(13))
\begin{align}
 \EE_{\rm br}|S_{ja}|^2&\ge e^{-C(\log L)^2}\EE_{B_0}W,\nonumber\\
 \EE_{\rm br}\big[|\mu|\,|S_{ja}|^2\big]
 &\le e^{-cL}\EE_{\rm br}|S_{ja}|^2 .
 \label{branch-rel}
\end{align}

\paragraph{Outer-layer conditioning, thinning, and closing all ports at fixed absorption.} On the torus of side \(b_N\), nest \(b_l\)-tiles for levels \(n\le l\le m<N\) with one uniform offset. Select each tile independently with probability \(q_l=\exp(-b_l^{d+4})\); a selected tile preempts all its descendants even if it later fails acceptance. Draw the true iid potentials first, and accept each eligible tile with probability \(p_l L_l^{\rm br}\) (\(p_l=q_l\)), where \(L_l^{\rm br}\) is the branch likelihood relative to the true tile law. Crucially, the branch law keeps every site of the outer shell \(B_0\) and the tile's outer buffer at its untouched iid law, so the exterior elimination defining \(D_0\) and \(k\) never touches \(v_{B_0}\).

With torus chord data \(f(x)=\frac{b_N}{2\pi}(\cos(2\pi x_j/b_N),\sin(2\pi x_j/b_N))_{j=1}^d\), initial screening at a large fixed starting level \(n\) bounds \(b_N^{-d}\EE\mathcal Q_{\rm start}(f)\le C_n\) uniformly in \(m,N\) and \(0<s\le1\) (Supplement, Part~II, Eq.~(14)): a \(d\)-dimensional support-growth argument on cores of side \(Q\) yields a net observation estimate (Eq.~(15)), which combines with multiscale band crossings at radii \(r_j=100QB_1^j\) to establish stretched-exponential decay of remote transmission.

We then close accepted levels in increasing order \(l=n,\dots,m\), retaining each level-\(l\) tile independently with probability \(\theta\) decreased from \(1\) to \(0\). Write \(F_l(\theta)=b_N^{-d}\EE\mathcal Q(f)\) and \(Z_l(\theta)\) for the expected oriented energy per volume from surviving level-\(l\) roots to ports outside their immediate parent tile (\(Z_l\le 2F_l\)). Differentiating in \(\theta\) and applying Eq.~\eqref{branch-rel} gives the first bound below, while for \(l<m\) a parent-child comparison yields the second (Supplement, Part~II, Eqs.~(16)--(17)):
\begin{align}
 -F_l'(\theta)&\le C B_l+C e^{-cL_l}Z_l(\theta)/\theta,\nonumber\\
 Z_l(\theta)&\le \theta K_l F_l(\theta)+C\theta B_l
  \qquad(l<m),
 \label{thinning}
\end{align}
with \(B_l=p_lq_lb_l^{2-d}\) and \(\log K_l\le\operatorname{pol}(b_{l+1})\). The outer-layer conditioning in the second line of Eq.~\eqref{thinning} is delicate: one freezes the absence of selected strict ancestors of the parent tile, all exterior data, and the thin buffer of the parent outside \(V_{\rm par}\cup B_{0,\rm par}\), leaving the parent selector and the entire interior \(V_{\rm par}\cup B_{0,\rm par}\) free. Conditioning on a specific descendant's acceptance would bias \(B_{0,\rm par}\). Instead, Supplement, Part~II (before Eq.~(14)) constructs a single pointwise envelope summed over all \(2^{|V_{\rm par}|}\) candidate descendant subsets whose true-\(V_{\rm par}\) expectation is at most \(\exp(\operatorname{pol}(b_{l+1}))W\), without averaging \(B_{0,\rm par}\). Dropping descendant acceptance indicators and retaining only the \(3^d\) independent survival marks bounds the children's contribution by \(\theta\exp(\operatorname{pol}(b_{l+1}))\EE_{B_{0,\rm par}}W\), while in the \emph{exact same} ensemble the parent itself is selected and accepted with probability \(q_{l+1}p_{l+1}\), contributing at least \(q_{l+1}p_{l+1}e^{-C(\log L_{l+1})^2}\EE_{B_{0,\rm par}}W\) by Eq.~\eqref{branch-rel} over the identical unbiased iid law on \(B_{0,\rm par}\).

At the top level \(l=m\) there is no parent alternative; instead, the fixed physical absorption \(sI\) caps the final step. Because \(\|\mathcal G\|\le1/s\), exponential Combes--Thomas conjugation at rate \(c_d s\) gives \(|\mathcal G_{xy}|\le(2/s)e^{-c_ds\,\operatorname{dist}(x,y)}\) for every open port configuration, yielding \(Z_m(\theta)\le C\theta s^{-d-4}\) (Supplement, Part~II, Eq.~(18); a port-commutator identity in Eq.~(20a) similarly gives a deterministic \(C_ds^{-2}\) outgoing second moment per row). Integrating Eq.~\eqref{thinning} with \(\min(2/\theta,K_l)\) for \(l<m\), and with \(\min(2F_m/\theta,Cs^{-d-4})\) at \(l=m\), bounds the supremum \(\mathcal M\) of \(F_l(\theta)\) by (Supplement, Part~II, Eq.~(19))
\begin{align}
 \mathcal M&\le C_n+C\sum_{l\ge n}B_l+Ce^{-cL_m}\nonumber\\
 &\quad+C\!\left[\sum_{l\ge n}e^{-cL_l}(1+\log K_l)
  +e^{-cL_m}\log(1/s)\right]\mathcal M .
 \label{sup-bound}
\end{align}
Fix \(n\) large so the series coefficient is less than \(1/4\). For each small \(s>0\), choose the top scale \(b_m\in[\sqrt{\log(1/s)},\,3\sqrt{\log(1/s)}]\): this simultaneously enforces the cell height condition \(s\le e^{-c_*L_m}\) and makes \(Ce^{-cL_m}\log(1/s)<1/4\). Thus \(\mathcal M\) is bounded uniformly in \(N>m\) and small \(s\) (larger \(s\) follow immediately from Combes--Thomas decay). At \(\theta=0\) for \(l=m\), \emph{every} auxiliary port is closed and all potentials are restored to their true iid values. Sending \(N\to\infty\) at fixed \(s\) gives (Supplement, Part~II, Eq.~(20))
\begin{equation}
 2s^2\sum_x |x|^2\EE|G_s(x,0)|^2\le C ,
 \label{resolvent-20}
\end{equation}
uniformly on compact subsets of \((-2d-\lambda,2d+\lambda)\).

\paragraph{Band edges via two cuts around one free layer.} To cover neighborhoods of the spectral edges \(\pm(2d+\lambda)\) and beyond, where the interior carrier loses its margin, we use the depleted-graph fractional-moment method of Aizenman, Schenker, Friedrich, and Hundertmark~\cite{ASFH} (Supplement, Part~II, Sec.~4). Work near \(-2d-\lambda\) on induced Dirichlet subgraphs \(\Omega\subset\mathbb Z^d\) with resolvents \(G_\Omega\). For \(0<q<1\), two-site Schur complementation bounds every one-entry \(q\)-moment uniformly, conditional on all sites except its one or two endpoints. Fix \(0<p<1/2\) and concentric max-norm boxes \(U=\Omega\cap\Lambda_R(x)\) and \(U'=\Omega\cap\Lambda_{R+1}(x)\). For \(y\notin U'\), decoupling first across \(\partial U\) on the left and then across \(\partial U'\) on the right (with edges oriented outward in \(\Omega\)) gives
\begin{align}
 G_\Omega(x,y)&=\sum_{(i,j)\in\partial U}\sum_{(k,l)\in\partial U'}
  G_U(x,i)\nonumber\\
 &\qquad\times G_\Omega(j,k)\,G_{\Omega\setminus U'}(l,y) .
 \label{double-cut}
\end{align}
These two cuts around one free layer exclude the separating shell \(U'\setminus U\) from both outer resolvents \(G_U\) and \(G_{\Omega\setminus U'}\), while both endpoints \(j,k\) of the middle factor \(G_\Omega(j,k)\) lie inside \(U'\setminus U\). Consequently, integrating \(|G_\Omega(j,k)|^p\) over the one or two potentials at \(j,k\) first leaves both outer factors fixed, and the remaining expectations of \(|G_U(x,i)|^p\) and \(|G_{\Omega\setminus U'}(l,y)|^p\) factorize by independence on the disjoint sets \(U\) and \(\Omega\setminus U'\).

Subdividing \(\Lambda_R(x)\) into subboxes of side comparable to \(R^{1/(4(d+1))}\) ensures that, outside an event of probability \(CR^d\exp(-cR^{d/(4(d+1))})\), every subbox contains a site with \(\lambda\omega_z\ge0\), giving the Dirichlet operator on \(U\) a spectral gap at least \(c_{d,\lambda}R^{-1/4}\) above \(-2d-\lambda\). For \(E\le -2d-\lambda+c_{d,\lambda}R^{-1/4}/2\), Combes--Thomas conjugation yields \(|G_U(x,i)|\le CR^{1/4}e^{-cR^{3/4}}\) at \(\partial U\), and Cauchy--Schwarz with the uniform \(2p\)-moment on the rare event gives a boundary \(p\)-moment \(b_R\) decaying faster than every power of \(R^{-1}\). Summing Eq.~\eqref{double-cut} incurs a factor \(CR^{2d-2}b_R<1/2\) for fixed large \(R\); iterating in \(\Omega\setminus U'\) yields exponential fractional-moment decay throughout a fixed edge neighborhood and beyond (with the upper edge obtained by potential reflection and checkerboard conjugation). Because \(\|G_s\|\le 1/s\) implies \(s^2|G_s|^2\le s^p|G_s|^p\), Eq.~\eqref{resolvent-20} extends uniformly across both edges and outside \(\Sigma\), and hence to all \(E\in\RR\) and \(0<s\le1\) by a finite interior cover. Finally, \(s\sum_x|G_s(x,0)|^2=\Im G_s(0,0)\) has expectation at most \(\pi/(2\lambda)\) by one-site integration over \(\omega_0\), so \((1+|x|_\infty)^2\le 2+2|x|^2\) together with Eq.~\eqref{resolvent-20} proves Eq.~\eqref{resolvent-bound}.

\section{From the resolvent to real-time transport}\label{sec:realtime}

We now give the complete passage from the global resolvent bound Eq.~\eqref{resolvent-20} to the real-time bounds Eqs.~\eqref{mean-upper}--\eqref{as-upper} of Theorem~\ref{th:upper} (corresponding to Supplement, Part~II, Eqs.~(21) and (24)--(25)). Let \(X_j\) denote multiplication by \(x_j\), \(v_j=i[H,X_j]\) the bounded velocity operator (\(\|v_j\|\le2\)), and \(\tau(C)=\EE\langle\delta_0,C\delta_0\rangle\) the trace on bounded covariant operators. Translation invariance and Cauchy--Schwarz give cyclicity \(\tau(AB)=\tau(BA)\). Writing \(P_H(da)\) for the projection-valued spectral measure of \(H\) (so \(P_H(B)=\one_B(H)\)), left and right spectral multiplication commute in the trace Hilbert space and define positive symmetric Borel measures on \(\RR^2\),
\begin{align}
 \Phi_j(da,db)&=\tau\big(P_H(da)\,v_j\,P_H(db)\,v_j\big),
 \nonumber\\
 \Phi&=\sum_{j=1}^d\Phi_j,\qquad
 p_s(r)=\frac{s}{r^2+s^2} .
 \label{phi-def}
\end{align}
Each \(\Phi_j\) has total mass \(\tau(v_j^2)=\EE\|v_j\delta_0\|^2=2\) and marginals bounded by \(\|v_j\|^2\,dE/(2\lambda)\), since conditioning off the origin writes \(G_s(0,0)=(\lambda\omega_0-z)^{-1}\) with \(\Im z\ge s>0\) and integration over \(\omega_0\in[-1,1]\) bounds \(\EE\Im G_s(0,0)\le\pi/(2\lambda)\).

Let \(A_s=\Im G_s=p_s(H-E)=sG_s^*G_s=sG_sG_s^*\). At fixed \(s>0\), exponential decay of \(G_s\delta_0\) justifies \(G_sv_jG_s=iG_s[H,X_j]G_s=i[X_j,G_s]\) on finitely supported vectors; since \(X_j\delta_0=0\), \((G_sv_jG_s\delta_0)(x)=ix_jG_s(x,0)\). By cyclicity of \(\tau\) and \(v_j^*=v_j\),
\begin{align*}
 \tau(A_s v_j A_s v_j)
 &=s^2\tau\big((G_s^* v_j G_s^*)(G_s v_j G_s)\big)\\
 &=s^2\EE\|G_sv_jG_s\delta_0\|^2
  =s^2\sum_x x_j^2\EE|G_s(x,0)|^2 .
\end{align*}
Summing over \(j=1,\dots,d\) and applying Eq.~\eqref{resolvent-20} gives the uniform two-current Poisson bound (Supplement, Part~II, Eq.~(21))
\begin{align}
 K(E,s)&=\sum_{j=1}^d\tau(A_s v_j A_s v_j)\nonumber\\
 &=\iint p_s(a-E)p_s(b-E)\,d\Phi(a,b)\nonumber\\
 &=s^2\sum_x |x|^2\EE|G_s(x,0)|^2\le C_{d,\lambda}
 \label{poisson-K}
\end{align}
for all \(E\in\RR\) and \(0<s\le1\). (Covering any bounded Borel set \(B\) by intervals of length \(r\in(0,1]\) and setting \(s=r\) also gives the off-diagonal spectral bound \(\Phi\{a\in B,\ |a-b|\le r\}\le Cr|B_{2r}|\), Supplement, Part~II, Eq.~(22), where \(B_r=\{E:\operatorname{dist}(E,B)\le r\}\) and \(|\cdot|\) is Lebesgue length.)

To pass to real time, introduce the bounded covariant displacement cocycle
\begin{equation}
 Y_j(t)=U_t^*X_jU_t-X_j=\int_0^t U_v^*v_jU_v\,dv .
 \label{cocycle}
\end{equation}
Since \(X_j\delta_0=0\), we have \(\one_B(H)X_jU_t\delta_0=U_t\one_B(H)Y_j(t)\delta_0\), connecting directly to the output-energy measure \(\nu_t^\omega\) in Eq.~\eqref{output-def}, with total mass \(\sum_j\|Y_j(t)\delta_0\|^2=M_\omega(t)\). Moreover, \(t\mapsto Y_j(t)\delta_0\) is norm continuous because \(\|Y_j(t+u)-Y_j(t)\|\le 2|u|\), and \(Y_j(t+u)-Y_j(t)=U_t^*Y_j(u)U_t\). Since \(U_t\) is unitary and commutes with \(\one_B(H)\), while \(Y_j(u)\) is self-adjoint and covariant, cyclicity of \(\tau\) yields
\begin{align*}
 &\EE\big\|\one_B(H)\big(Y_j(t+u)-Y_j(t)\big)\delta_0\big\|^2
  =\tau\big(\one_B(H)Y_j(u)^2\big)\\
 &\quad=\int_0^u\!\!\int_0^u
   \tau\big(\one_B(H)e^{i(v-w)H}v_je^{-i(v-w)H}v_j\big)\,dv\,dw .
\end{align*}
Evaluating the integrand against \(\Phi_j(da,db)\), applying Fubini's theorem (as \(\Phi_j\) is finite), and summing over \(j\) proves the exact output-localized increment identity (Supplement, Part~II, Eq.~(24))
\begin{align}
 &\EE\sum_{j=1}^d
  \big\|\one_B(H)\big(Y_j(t+u)-Y_j(t)\big)\delta_0\big\|^2
  \nonumber\\
 &\qquad=\iint_{a\in B}
  \left|\frac{e^{iu(a-b)}-1}{a-b}\right|^2 d\Phi(a,b) ,
 \label{increment-id}
\end{align}
for all deterministic \(t,u\in\RR\) and Borel sets \(B\) (with the integrand equal to \(u^2\) on \(a=b\)).

For \(|u|\ge1\), put \(s=1/|u|\in(0,1]\). Every real \(r=a-b\) obeys \(|(e^{iur}-1)/r|^2\le \min(u^2,4/r^2)\le 8/(s^2+r^2)=8|u|\,p_s(r)\). Whenever \(a\in B\), we have \([a-s,a+s]\subset B_s\), and for every \(E\in[a-s,a+s]\) the inequality \((b-E)^2\le 2(b-a)^2+2s^2\) implies \(p_s(b-E)\ge \frac13 p_s(b-a)\). Since \(\int_{a-s}^{a+s}p_s(a-E)\,dE=\pi/2\), it follows that \(\int_{B_s}p_s(a-E)p_s(b-E)\,dE\ge(\pi/6)p_s(a-b)\), proving the pointwise kernel domination (Supplement, Part~II, Eq.~(24a))
\begin{align}
 &\one_B(a)\left|\frac{e^{iu(a-b)}-1}{a-b}\right|^2\nonumber\\
 &\qquad\le C|u|\int_{B_s} p_s(a-E)p_s(b-E)\,dE ,
 \label{kernel-dom}
\end{align}
with \(C=48/\pi\). Integrating Eq.~\eqref{kernel-dom} against \(d\Phi\) and using Tonelli's theorem together with Eq.~\eqref{poisson-K} bounds the left-hand side of Eq.~\eqref{increment-id} by
\begin{equation}
 C|u|\int_{B_{1/|u|}}K(E,1/|u|)\,dE\le C'|u|\,|B_{1/|u|}|
 \label{inc-bound}
\end{equation}
for all \(|u|\ge1\). For \(|u|\le1\), bounded velocity gives the direct bound \(4du^2\). Setting \(t=0\) and \(B=\Sigma=[-2d-\lambda,2d+\lambda]\) (so \(\one_\Sigma(H)=I\) a.s. and \(|\Sigma_{1/|u|}|\le|\Sigma_1|=4d+2\lambda+2\)) immediately yields \(\EE M_\omega(u)\le C_{d,\lambda}|u|\) for \(|u|\ge1\) and \(\EE M_\omega(u)\le 4du^2\le 4d|u|\) for \(|u|\le1\), proving Eq.~\eqref{mean-upper} for all real times without time averaging. Setting \(t=0\) and \(B=J\) an interval (so \(|J_{1/u}|=|J|+2/u\)) in Eq.~\eqref{inc-bound} also yields the interval collar bound (Supplement, Part~III, Eq.~(III.5))
\begin{equation}
 \EE\nu_t^\omega(J)\le C_{d,\lambda}(|J|+t^{-1})
 \qquad(t\ge1,\ J\text{ an interval}),
 \label{collar}
\end{equation}
with no spectral-type hypothesis.

Finally, fix \(T\ge2\) and set \(Y(t)=(Y_1(t),\dots,Y_d(t))\). Partition \([0,2T]\) by the dyadic meshes of step \(h_k=2T2^{-k}\) (\(k\ge0\)), and let
\begin{equation}
 \Delta_k=\max_{0\le m<2^k}
 \big\|\big(Y((m+1)h_k)-Y(mh_k)\big)\delta_0\big\| .
\end{equation}
By norm continuity of \(t\mapsto Y(t)\delta_0\) and binary expansion of \(t/(2T)\), every \(0\le t\le 2T\) satisfies \(\sqrt{M_\omega(t)}=\|Y(t)\delta_0\|\le\sum_{k=0}^\infty\Delta_k\). Bounding \(\Delta_k^2\) by the sum over all \(2^k\) edges of level \(k\) and applying Eq.~\eqref{inc-bound} (with \(B=\Sigma\)) when \(h_k\ge1\) and the short-time bound \(4dh_k^2\) when \(h_k<1\) gives
\begin{equation}
 \EE(\Delta_k^2)\le C'\min\!\big(T,\,T^2 2^{-k}\big) .
 \label{dyadic-level}
\end{equation}
Applying Minkowski's inequality in \(L^2(\PP)\) yields
\begin{align*}
 \big(\EE\sup_{0\le t\le 2T}M_\omega(t)\big)^{1/2}
 &\le\sum_{k=0}^\infty\big(\EE\Delta_k^2\big)^{1/2}\\
 &\le C_1\!\left(\sum_{2^k\le T}\sqrt T
  +\sum_{2^k>T}T2^{-k/2}\right)\\
 &\le C''\sqrt T(1+\log T) .
\end{align*}
Squaring gives the all-time maximal inequality (Supplement, Part~II, Eq.~(25))
\begin{equation}
 \EE\sup_{0\le t\le 2T}M_\omega(t)
 \le C\,T(1+\log T)^2\quad(T\ge2) .
 \label{maximal-all}
\end{equation}
For any fixed \(\epsilon>0\), evaluate Eq.~\eqref{maximal-all} at \(T=2^n\) (\(n\ge1\)), divide by \(2^n n^{3+\epsilon}\), and sum over \(n\): by Tonelli's theorem the series of nonnegative random variables \(\sum_{n\ge1}(2^n n^{3+\epsilon})^{-1}\sup_{2^n\le t\le 2^{n+1}}M_\omega(t)\) has finite expectation and is therefore finite almost surely. Its terms tend to zero, so \(M_\omega(t)=o_\omega(t\log^{3+\epsilon}(2+t))\) as \(t\to+\infty\). Intersecting over the countable family \(\epsilon=1/k\) (\(k\ge1\)) yields a single probability-one event on which Eq.~\eqref{as-upper} holds for every \(\epsilon>0\), completing the proof of Theorem~\ref{th:upper}.\hfill\(\square\)

\section{Nonconcentration of the unfiltered slope}\label{sec:nonconc}

\begin{figure*}[t]
\centering
\IfFileExists{assets/Result.pdf}{\includegraphics[width=\linewidth]{assets/Result.pdf}}{}
\caption{\textbf{Output energy partition and slope nonconcentration in \(d=3\).} Schematic of the almost-sure spectrum \(\Sigma=[-6-\lambda,6+\lambda]\) partitioned into the open mobile interior \(I=(-r_-,r_-)\) (containing the free band \([-6,6]\)), the unresolved intermediate strip \(F=\{r_-\le |E|<r_+\}\) with closure \(F_{\rm cl}=\{r_-\le |E|\le r_+\}\), and the open localized exterior \(O^\circ=\{|E|>r_+\}\) (with compact exterior \(O=\Sigma\cap\{|E|\ge r_+\}\)). For the random operator \(H_\omega\), single-site spectral averaging gives \(P_H(\{\pm r_-\})=P_H(\{\pm r_+\})=0\) almost surely, so \(\nu_{t,x}^\omega(F)=\nu_{t,x}^\omega(F_{\rm cl})\) simultaneously for all \(t>0\) and all sites \(x\). For deterministic test fields \(H_v\) in the proof of Theorem~\ref{th:nonconc}, spectral exclusion avoids the closed strip \(F_{\rm cl}\) including all four endpoints \(\pm r_-,\pm r_+\). Sweeping the single isolated eigenvalue \(6+h\) of \(\mathcal A+v(h)Q\) across the exterior window \(r_+-6<h<3c_*\lambda^2\) and the interior window \(0<h<r_--6\) forces one fixed nondegenerate closed interval \(J_*\) inside the support \(K_0\) of every compactly supported weak subsequential limit of \(Z_\omega(t)\), ruling out any deterministic late-time center \(c_t\).}
\label{fig:partition}
\end{figure*}

We now work in \(d=3\), where \(\Sigma=[-6-\lambda,6+\lambda]\), and present the output energy partition, the weak-disorder verification of Eq.~\eqref{local-laws}, and the decisive proof of Theorem~\ref{th:nonconc}. Full technical proofs appear in the Supplement, Part~III, Secs.~III.1--III.3, Eqs.~(III.1)--(III.14).

\paragraph{Output energy partition and endpoint assignment.} Split \(\Sigma\) into the open mobile interior \(I=(-r_-,r_-)\), the open localized exterior \(O^\circ=\{|E|>r_+\}\) (and its closure inside the spectrum, \(O=\Sigma\cap\{|E|\ge r_+\}\)), and the unresolved strip \(F=\{r_-\le |E|<r_+\}\) with closure \(F_{\rm cl}=\{r_-\le |E|\le r_+\}\) (Fig.~\ref{fig:partition}). Because \(\nu_{t,x}^\omega\) resolves energy \emph{after} applying the displacement \(Y_j(t)\), orthogonality yields the exact additive decomposition
\begin{equation}
 Z_\omega(t)=\nu_t^\omega(I)+\nu_t^\omega(F)+\nu_t^\omega(O).
 \label{partition-sum}
\end{equation}
For the random Hamiltonian \(H_\omega\), single-site spectral averaging at each site \(x\in\mathbb Z^3\) (Supplement, Part~II, Sec.~5) gives \(\EE\mu_{x,\omega}(\{a\})=0\) for every deterministic energy \(a\). Taking \(a\in\{\pm r_-,\pm r_+\}\) and intersecting over the countable site basis gives \(P_H(\{a\})=0\) almost surely as an operator. Hence \(\nu_{t,x}^\omega(F)=\nu_{t,x}^\omega(F_{\rm cl})\) simultaneously for all \(x\in\mathbb Z^3\) and all \(t>0\) on one full-probability event, with no uniform estimate on shrinking neighborhoods. By contrast, when transferring constraints to a \emph{deterministic} test Hamiltonian \(H_v\) below, no site averaging is available, so spectral exclusion must avoid the entire closed strip \(F_{\rm cl}\) including all four endpoints \(\pm r_-,\pm r_+\) (Fig.~\ref{fig:partition}).

\paragraph{Weak-disorder verification and the residual strip.} At sufficiently weak fixed \(\lambda>0\), Theorem~\ref{th:upper} provides tightness of \(\{Z_\omega(t)\}_{t\ge1}\) and the collar bound Eq.~\eqref{collar} unconditionally. To verify Eq.~\eqref{local-laws}, take the enlarged three-dimensional window parameters of Ref.~\cite{Transport38}, O1: with \(\mathcal A\) nearest-neighbor adjacency, \(g_0=\lim_{h\downarrow0}\langle\delta_0,(6+h-\mathcal A)^{-1}\delta_0\rangle\), and \(c_*=g_0/3\), set
\begin{align}
 r_0&=6+c_*\lambda^2,\qquad w=\epsilon\lambda^4\big(1+\log(1/\lambda)\big)^{192},\nonumber\\
 r_-&=r_0-w,\qquad
 r_+=r_0+\frac{\lambda^4\log(1/\lambda)}{72\pi^2}+C_0\lambda^4 .
 \label{enlarged-window}
\end{align}
Fix \(\epsilon>0\) and the second offset \(\epsilon/2\) before choosing the weak-disorder threshold, so the larger open window covers \(\bar I\) and \(0<r_--6<r_+-6<3c_*\lambda^2\). Under the enlarged-window finite-matrix hypotheses of Ref.~\cite{Transport38} (Sections~II--III, O1, and Pt1--Pt6; Supplement SP2--SP3, SP6, SP11--SP13, Ht1--Ht5, and C1--C9 including (C31)), every real smooth \(g\in C_c^\infty\) supported in that larger window obeys the deterministic-time one-time Gaussian heat limit together with the matched mean second moment \(\lim_{t\to\infty}\EE[t^{-1}\|XU_tg(H)\delta_0\|^2]=6\int g^2 D\rho\,dE\) (\(\rho(E)\,dE=\EE\mu_\omega(dE)\)). Truncating \(|x/\sqrt t|^2\) at height \(R\), matching against the limiting Gaussian second moment, and sending \(R\to\infty\) upgrades convergence to \(L^1(\PP)\), while the smooth commutator bound of Appendix~\ref{app:duration} transfers \(Z_g(t)\) to \(\int g^2\,d\nu_t^\omega\) at \(O_g(t^{-1/2})\) cost; polarization gives the interior law in Eq.~\eqref{local-laws}. On \(O^\circ=\{|E|>r_+\}\), strong dynamical localization~\cite{Transport38} (O1; Supplement S1--S5) covers the support of every test by finitely many localization neighborhoods, yielding \(\EE\sup_{t\ge T}\int g^2\,d\nu_t^\omega=O_g(T^{-1})\) and hence the exterior law in Eq.~\eqref{local-laws} even in \(L^1(\PP)\).

Combining these local \(L^1\) laws with Eq.~\eqref{collar} on collars of width \(a\downarrow0\) around \(\pm r_-\) and \(\pm r_+\) (taking \(t\to\infty\) before \(a\downarrow0\)) gives the prescribed-time decomposition (Supplement, Part~III, Sec.~III.2, Eq.~(III.9))
\begin{align}
 Z_\omega(t)&=A_I(\omega)+\nu_t^\omega(F)+o_{L^1(\PP)}(1),\nonumber\\
 A_I(\omega)&=6\int_I D\,d\mu_\omega>0,\qquad
 \EE\nu_t^\omega(F)\le C_{3,\lambda}(|F|+2/t).
 \label{full-decomp}
\end{align}
(With only Eq.~\eqref{local-laws} and Eq.~\eqref{collar}, the same collar argument yields Eq.~\eqref{full-decomp} in probability.) Positivity of \(A_I(\omega)\) follows from a smooth bump inside \((-6,6)\) whose functional calculus changes by \(O(\lambda)\) uniformly in the field. Moreover, including the offset \(\epsilon/4\) before choosing \(\lambda\) shows that the inner strip layer \(r_0-w\le|E|<r_0-w/2\) inside \(F\) has strictly positive limiting mean output \(6\int_{\rm layer}\rho D\,dE>0\), confirming that even a narrow remainder can shift the slope.

\paragraph{Decisive proof idea of Theorem~\ref{th:nonconc}.} Suppose along deterministic times \(t_k\to\infty\) the laws of \(Z_\omega(t_k)\) converge weakly to a probability measure with compact support \(K_0\subset[0,\infty)\). To defeat any possible compensation between \(A_I(\omega)\) and \(\nu_t^\omega(F)\), we transfer the closed support constraint \(K_0\) together with Eq.~\eqref{local-laws} to deterministic test Hamiltonians whose spectra avoid \(F_{\rm cl}\) completely (Supplement, Part~III, Sec.~III.3).

\emph{1. Short cylinder transfer to a prescribed field.} Retain all translated sources and cross terms in the positive matrix measure
\begin{equation}
 B_t^{xy}(dE)=\frac1t\sum_{j=1}^3\langle Y_j(t)\delta_x,P_H(dE)Y_j(t)\delta_y\rangle .
 \label{matrix-B}
\end{equation}
By Cauchy--Schwarz over Borel partitions, \(\|B_t^{xy}\|_{\rm TV}\le\sqrt{\nu_{t,x}^\omega(\Sigma)\nu_{t,y}^\omega(\Sigma)}\). Since \([H,Y_j(t)]=U_t^*[H,X_j]U_t-[H,X_j]\) has uniformly bounded norm, commuting \(H\) past \(Y_j(t)\) yields
\begin{equation}
 \left|\int\varphi(E)\,[(H-E)B_t(dE)]^{xy}\right|
 \le C\|\varphi\|_\infty\sqrt{\nu_{t,y}^\omega(\Sigma)/t} .
 \label{B-comm}
\end{equation}
Now fix \emph{any} deterministic potential field \(v\in[-\lambda,\lambda]^{\mathbb Z^3}\). For each integer \(m\ge1\), the cylinder event \(\{|\lambda\omega_x-v_x|<1/m\ \text{for all }|x|_\infty\le m\}\) has strictly positive probability. By translation covariance, weak convergence to \(K_0\), and Eq.~\eqref{local-laws}, at sufficiently late \(t_{k_m}\) the combined failure probability on the cube \(\{|x|_\infty\le m\}\) of (i) \(\operatorname{dist}(\nu_{t,x}^\omega(\Sigma),K_0)<1/m\) and (ii) matching the first \(m\) tests from countable dense smooth families in \(I\) and \(O^\circ\) to within \(1/m\) is strictly smaller than the cylinder probability. Selecting a realization in the intersection for each \(m\) gives uniform total-variation bounds \(1+\max K_0\) on every fixed pair \((x,y)\). A countable diagonal weak limit on \(\Sigma\) (using continuity of site functional calculus under coordinatewise convergence and passing the finite hopping row to the limit in Eq.~\eqref{B-comm}) produces a matrix measure \(B\) for \(H_v\) obeying
\begin{gather}
 (H_v-E)B(dE)=0,\quad B^{xx}(\Sigma)\in K_0,\nonumber\\
 \|B^{xy}\|_{\rm TV}\le\max K_0,\nonumber\\
 B^{xx}|_I=6D\,\mu_{x,v}|_I,\qquad B^{xx}|_{O^\circ}=0 .
 \label{B-limit}
\end{gather}
For any gap energy \(e\in\Sigma\setminus\sigma(H_v)\), taking \(p(a)=1-(a-e)^2/L_0^2\) with \(L_0>\max_{a\in\Sigma}|a-e|\) gives \(\inf_{J_e}p>\|p(H_v)\|\) on a neighborhood \(J_e\) of \(e\). Iterating \(p(E)^kB=p(H_v)^kB\) and bounding the row \(\ell^1\) norm by \(C(1+k)^{3/2}\|p(H_v)\|^k\) via nearest-neighbor range and Cauchy--Schwarz forces \(|B^{xy}|(J_e)=0\). Thus \(\operatorname{supp}B^{xy}\subset\sigma(H_v)\), yielding the spectral-exclusion principle
\begin{equation}
 \sigma(H_v)\cap F_{\rm cl}=\varnothing
 \quad\Longrightarrow\quad
 6\int_I D\,d\mu_{0,v}\in K_0 .
 \label{exclusion}
\end{equation}

\emph{2. Sweeping one level across the strip.} Checkerboard conjugation transforms \(-\mathcal A+vQ\) into \(\mathcal A+vQ\) while preserving site spectral measures. Let \(Q\) project onto a cube of side \(L=\lceil C_1\lambda^{-1/2}\rceil\) containing \(0\), and consider \(H_v=\mathcal A+vQ\) for scalar \(0<v<\lambda\). For \(h\ge0\), the two largest eigenvalues \(b_1(h),b_2(h)\) of \(T_L(h)=Q(6+h-\mathcal A)^{-1}Q\) obey \(b_1(0)\asymp L^2\), the Perron--Frobenius gap \(b_1(0)-b_2(0)\ge cL^2\) (derived from the \((1+|x-y|)^{-1}\) edge Green's function), and \(\|T_L(h)-T_L(0)\|\le CL^3\sqrt h\) (Supplement, Part~III, Eq.~(III.14)). Choosing \(C_1\) large so \(1/b_1(0)<\lambda/2\) and then \(\lambda\) small so \(L\sqrt h\) is small compared with the gap on \(0<h<3c_*\lambda^2\), strict monotonicity of \(b_1(h)\) ensures that \(v(h)=1/b_1(h)\in(0,\lambda)\) satisfies \(v(h)b_2(0)<1\). Thus \(\sigma(H_{v(h)})=[-6,6]\cup\{6+h\}\) has a single simple isolated eigenvalue at \(6+h\) whose normalized origin weight \(m(h)\) is strictly positive, continuous, and satisfies \(m(h)\to0\) as \(h\downarrow0\) (since the squared \(\ell^2\) norm of \((6+h-\mathcal A)^{-1}Q\phi(h)\) diverges at least as \(c_Lh^{-1/2}\)).

\emph{3. Real analyticity of the band weight and two-regime dichotomy.} Set \(B_{\rm band}(v)=6\int_{[-6,6]}D(E)\,d\mu_{0,v}(E)\). Each entry of the free three-dimensional propagator decays as \(O((1+|t|)^{-3/2})\) by stationary phase, giving continuous boundary values \(R(E\pm i0)=Q(E\pm i0-\mathcal A)^{-1}Q\) on \([-6,6]\). At \(\pm6\), \(I-vR(\pm6\pm i0)\) is invertible because \(vb_1(0)>1>vb_2(0)\) and \(R(-6\pm i0)<0\); at every interior energy \(E\in(-6,6)\), any null vector \(q\) of \(I-vR(E\pm i0)\) has Fourier polynomial \(\widehat q\) vanishing on regular patches of \(2\sum_j\cos k_j=E\), forcing divisibility by \(E-2\sum_j\cos k_j\) in the Laurent ring and hence a finitely supported eigenvector of \(H_v\), which is impossible by evaluating one step outside an extreme coordinate plane of its support (the finite-source Rellich argument; see Ref.~\cite{IM}, Sec.~2.1, Theorem~2.1). Hence \(R(I-vR)^{-1}\) is locally holomorphic in \(v\) uniformly on \([-6,6]\), excluding singular mass on \([-6,6]\) and making \(B_{\rm band}(v)\) real analytic on the connected open range of \(v(h)\).

For \(r_+-6<h<3c_*\lambda^2\), the level \(6+h\) lies in \(O^\circ\), so Eq.~\eqref{exclusion} puts \(B_{\rm band}(v(h))\in K_0\) (Fig.~\ref{fig:partition}). If \(B_{\rm band}\) varies there, its image contains a fixed nondegenerate closed interval \(J_*\subset K_0\). Otherwise analyticity forces \(B_{\rm band}(v)\equiv b_0\) throughout the connected range of \(v(h)\); then for \(0<h<r_--6\) the level \(6+h\) lies in \(I\), so Eq.~\eqref{exclusion} puts \(b_0+6D(6+h)m(h)\in K_0\), whose continuous strictly positive addition vanishing as \(h\downarrow0\) again yields a fixed nondegenerate closed interval \(J_*\subset K_0\) independent of the subsequence. Finally, if Eq.~\eqref{nonconc} failed, there would exist \(t_k\to\infty\) and centers \(c_k\in\RR\) with \(Z_\omega(t_k)-c_k\to0\) in probability; tightness bounds \(\{c_k\}\), yielding a Dirac weak limit \(\delta_{c_*}\) along a subsequence and contradicting \(J_*\subset K_0\). This completes the proof of Theorem~\ref{th:nonconc}.\hfill\(\square\)

\section{Testing prescribed-time and all-time convergence}\label{sec:slope}

Theorem~\ref{th:nonconc} rules out a deterministic late-time slope but leaves open whether \(Z_\omega(t)\) converges to a sample-dependent limit \(Z_\infty(\omega)\in(0,\infty)\). We now establish two structural convergence criteria---one for prescribed times and one for all real times---together with a conditional all-time reduction to the strip \(F\), and connect them to the remaining bounds of the model.

\paragraph{A single-column resolvent criterion at prescribed times.} For any Borel set \(B\subset\Sigma\), write \(M_B(t)=t\nu_t^\omega(B)\) (\(M_B(0)=0\)) and define the single-sample Laplace--Plancherel transform
\begin{align}
 \mathcal A_B(s)&=4s^2\int_0^\infty e^{-2st}M_B(t)\,dt\nonumber\\
 &=\frac{2s^2}{\pi}\int_{\RR}\sum_{j=1}^3\|P_H(B)X_jG_s(E)\delta_0\|^2\,dE ,
 \label{column-def}
\end{align}
where the energy integral runs over all of \(\RR\) even when \(B=F\), and the same sample appears in both \(P_H(B)\) and \(G_s(E)=(H-E-is)^{-1}\). Using only the unconditional mean bound \(\EE M_\omega(t)\le C_{3,\lambda}t\) of Theorem~\ref{th:upper} (which gives \(L^1\) increment regularity \(\EE|L_T(u)-L_T(v)|\le C(\sqrt u+\sqrt v)\sqrt{|u-v|}\) for \(L_T(u)=M_B(Tu)/T\) via the cocycle identity of Sec.~\ref{sec:realtime}), Supplement, Part~III, Sec.~III.4 proves the following equivalence.

\begin{proposition}[Column criterion]\label{prop:column}
Fix \(d=3\) and any \(\lambda>0\). For every Borel set \(B\subset\Sigma\) and any finite random variable \(L\),
\begin{equation}
 \nu_t^\omega(B)\xrightarrow[t\to\infty]{\PP}L
 \quad\Longleftrightarrow\quad
 \mathcal A_B(s)\xrightarrow[s\downarrow0]{\PP}L .
 \label{column-crit}
\end{equation}
The same equivalence holds separately in \(L^1(\PP)\), and for convergence of the expectations \(\EE\nu_t^\omega(B)\) and \(\EE\mathcal A_B(s)\) to a finite scalar.
\end{proposition}

Under Eq.~\eqref{full-decomp}, prescribed-time convergence of \(Z_\omega(t)\) in probability is therefore equivalent to the Cauchy condition \(\lim_{s,s'\downarrow0}\PP(|\mathcal A_F(s)-\mathcal A_F(s')|>\delta)=0\) for every \(\delta>0\), while under the \(L^1\) form of Eq.~\eqref{full-decomp} convergence of \(\EE Z_\omega(t)\) is equivalent to the scalar Cauchy condition for \(\EE\mathcal A_F(s)\). Convergence in probability still differs quantitatively from convergence in mean: whenever \(Z_\omega(t)\to Z_\infty(\omega)\) in probability,
\begin{equation}
 \limsup_{t\to\infty}\EE Z_\omega(t)-\EE Z_\infty(\omega)
 =\lim_{K\to\infty}\limsup_{t\to\infty}\EE(Z_\omega(t)-K)_+ ,
 \label{excess-mean}
\end{equation}
and likewise for \(\liminf\), showing that rare large readings can carry a mean excess even if \(\mathcal A_F(s)\) is Cauchy in probability (Supplement, Part~III, Eq.~(III.18)).

\paragraph{Exceptional times and finite-matrix recurrence at all real times.} The two samples in Eq.~\eqref{rankone} must be observed at identical times. Even strong prescribed-time convergence cannot by itself rule out block-by-block excursions along continuous real time. As a simple illustration, a scalar signal equal to one except for independent dips to zero on blocks \([2^n,2^{n+1})\), each with probability \(1/n\), tends to one along any prescribed sequence yet dips infinitely often almost surely [Fig.~\ref{fig:detector}(c)]; a bounded-speed moving pulse on \([T,2T]\) similarly satisfies \(R(t)^2/t\to1\) in \(L^1\) while oscillating between \(1\) and at least \((1+1/\sqrt2)^2\) on every trajectory (Supplement, Part~III, Sec.~III.5).

For the actual lattice evolution, the time spent near a vanishing slope obeys a further restriction: at the couplings of Theorem~\ref{th:main}, for every deterministic measurable \(r(t)>0\) tending to zero,
\begin{equation}
 \frac1T\int_T^{2T}\PP\{Z_\omega(t)\le r(t)\}\,dt\longrightarrow0 .\label{duration}
\end{equation}
Appendix~\ref{app:duration} proves Eq.~\eqref{duration} using the time-averaged part of Ref.~\cite{G}. Neither Eq.~\eqref{duration} nor the positive index density of Corollary~\ref{cor:joint} along prescribed schedules rules out sparse exceptional times in continuous evolution.

To test all real times directly in terms of finite matrices, compactify the slope and cover the late time axis by superexponential blocks in \(d=3\): set
\begin{equation}
 W_t=\frac{\sqrt{Z_\omega(t)}}{1+\sqrt{Z_\omega(t)}},\quad
 T_n=2^{4^n},\quad R_n=\lceil C_*T_{n+1}\rceil,
\end{equation}
with \(C_*>2e(6+\lambda)\). Let \(\Lambda_n=\{|x|_\infty\le R_n\}\) be nested Dirichlet cubes sharing potentials on overlaps, \(\mathcal F_n\) the \(\sigma\)-field of site potentials in \(\Lambda_n\), \(G_n\subset[T_n,T_{n+1}]\) a deterministic finite grid containing the endpoints with max gap \(d_n=o(\sqrt{T_n})\), and \(W_k^{[n]}\) the reading from the Dirichlet evolution in \(\Lambda_n\). For \(q\in\mathbb Q\cap(0,1)\) and \(n\ge2\), define the conditional excursion probabilities
\begin{align}
 p_n^+(q)&=\PP\big\{\max_{k\in G_n}W_k^{[n]}>q\mid\mathcal F_{n-2}\big\},\nonumber\\
 p_n^-(q)&=\PP\big\{\min_{k\in G_n}W_k^{[n]}<q\mid\mathcal F_{n-2}\big\},
 \label{dirichlet-probs}
\end{align}
which integrate only the independent box potentials in \(\Lambda_n\setminus\Lambda_{n-2}\) (note \(R_{n-2}=O(T_n^{1/4})\ll\sqrt{T_n}\)). By the Lipschitz grid bound, a factorial Dirichlet truncation bound \(Ce^{-cR_n}\), and parity-split conditional Borel--Cantelli martingale convergence, Supplement, Part~III, Sec.~III.5 proves the following exact criterion.

\begin{proposition}[Recurrence criterion]\label{prop:recurrence}
Fix \(d=3\) and any \(\lambda>0\). Write \(Q_*=\mathbb Q\cap(0,1)\). On a single event of probability one,
\begin{align}
 \limsup_{t\to\infty}W_t\notag\\
  &\!=\sup\big(\{0\}\cup\big\{q\in Q_*:\textstyle\sum_{n\ge2}p_n^+(q)=\infty\big\}\big),\nonumber\\
 \liminf_{t\to\infty}W_t\notag\\
  &\!=\inf\big(\{1\}\cup\big\{q\in Q_*:\textstyle\sum_{n\ge2}p_n^-(q)=\infty\big\}\big).
 \label{rec-crit}
\end{align}
At the weak-disorder couplings of Theorem~\ref{th:main} (via Corollary~\ref{cor:joint}), as well as under Eq.~\eqref{full-decomp}, almost-sure existence of a positive finite all-time slope \(\lim_{t\to\infty}Z_\omega(t)\in(0,\infty)\) is equivalent to probability zero for the double-divergence event
\begin{equation}
\begin{gathered} \exists\,q_-<q_+\ \text{in }\mathbb Q\cap(0,1):\\
 \ \sum_{n\ge2}p_n^-(q_-)=\infty\ \text{and}\ \sum_{n\ge2}p_n^+(q_+)=\infty .\end{gathered}
 \label{double-div}
\end{equation}
\end{proposition}

When a prescribed-time limit in probability \(W_t\to W_\infty\) is already known, Supplement, Part~III, Sec.~III.5, Eqs.~(III.23)--(III.24), further reduces all-time convergence \(W_t\to W_\infty\) a.s. to \(\sum_n p_n(\delta)<\infty\) a.s. for every rational \(\delta>0\), where \(p_n(\delta)=\PP(\max_{k\in G_n}|W_k^{[n]}-b_n|>\delta\mid\mathcal F_{n-2})\) compares the Dirichlet block against an \(\mathcal F_{n-2}\)-forecast \(b_n\) of a late finite-cube reference reading.

\paragraph{Conditional all-time reduction to the residual strip.} Proposition~\ref{prop:recurrence} tests the full unfiltered trajectory without separating energy bands. Isolating the unresolved strip \(F\) on one probability-one event through all real times requires corresponding all-time control on the interior \(I\). We state that all-time interior law explicitly as an extra hypothesis and prove the reduction only (Supplement, Part~III, Sec.~III.6).

\begin{proposition}[Conditional all-time reduction]\label{prop:reduction}
Fix \(d=3\) and \(\lambda>0\) in the enlarged-window regime Eq.~\eqref{enlarged-window} with offsets \(\epsilon\) and \(\epsilon/2\), so the open window \(I'\) for \(\epsilon/2\) contains \(\bar I=[-r_-,r_-]\). Assume the extra all-time interior hypothesis that, on one probability-one event, \(\int g^2\,d\nu_t^\omega\to6\int g^2D\,d\mu_\omega\) through all real \(t\to\infty\) for every real \(g\in C_c^\infty(I')\), together with the compact-exterior strong dynamical localization cover of \(O=\Sigma\cap\{|E|\ge r_+\}\) through both endpoints \(\pm r_+\)~\cite{Transport38} (O1, PDF p.~2; Supplement S1--S5). Then almost surely
\begin{equation}
 Z_\omega(t)=A_I(\omega)+\nu_t^\omega(F)+o_\omega(1)
 \quad\text{as real }t\to\infty,
 \label{all-time-red}
\end{equation}
and in particular \(\liminf_{t\to\infty}Z_\omega(t)\ge A_I(\omega)>0\) almost surely.
\end{proposition}

In the proof (Supplement, Part~III, Sec.~III.6), squeezing \(\one_I\) from inside and outside by a countable family of smooth cutoffs in \(I'\) and using single-site spectral averaging \(\mu_\omega(\{\pm r_-\})=0\) a.s. yields \(\nu_t^\omega(I)\to A_I(\omega)\) a.s. through all real times, while summing finitely many localization cutoffs covering the compact set \(O\) (including \(\pm r_+\)) gives \(\EE\sup_{t\ge T}\nu_t^\omega(O)=O_\lambda(T^{-1})\) and hence \(\nu_t^\omega(O)\to0\) a.s. by monotonicity along \(T=2^n\). Thus, under the extra hypothesis of Proposition~\ref{prop:reduction}, all-time convergence of \(Z_\omega(t)\) reduces exactly to existence of a finite limit of \(\nu_t^\omega(F)\) through all real times.

\paragraph{A smooth packet.} Recall \(X_j\) for multiplication by \(x_j\), and write \(\|X\psi\|^2=\sum_j\|X_j\psi\|^2\) and \(R_g(t)=\|XU_t g(H)\delta_0\|\). For fixed nonzero real \(g\in C_c^\infty(I_d)\) and sufficiently small fixed \(\lambda>0\) depending on the window, Henriksson~\cite{H}, Eq.~(4.10), gives a linear bound on \(\EE R_g(t)^2\). A dyadic estimate for displacement increments then yields, for every \(\epsilon>0\), almost surely
\begin{align}
 R_g(t)^2&=o\big(t(1+\log t)^{3+\epsilon}\big),\label{maximal}\\
 \limsup_{t\to\infty}\frac{\log(1+R_g(t)^2)}{\log t}&=1 .\label{exponent}
\end{align}
The lower bound in Eq.~\eqref{exponent} follows by applying Proposition~\ref{th:transfer} on \(\{g\ne0\}\) and inverting \(g\) as in Eq.~\eqref{inverse}. The upper estimate, proved in the Supplement, Part~I, Sec.~3, controls all real times for this packet. Theorem~\ref{th:upper} and Corollary~\ref{cor:joint} now lift both Eq.~\eqref{maximal} and Eq.~\eqref{exponent} directly to the unfiltered moment \(M_\omega(t)\), with the upper bound valid at every fixed \(\lambda>0\).

\paragraph{A fixed-band sample-weighted lower bound in three dimensions.} A bounded spatial measurement can miss a contribution to \(Z_\omega\) at large distances. Even without the enlarged window Eq.~\eqref{enlarged-window}, we can detect this loss on two fixed symmetric bands by comparing the mean slope with the moment of the limiting spatial law. Fix
\begin{equation}
 J=-6+(5e_2/8,7e_2/8),\qquad L=J\cup(-J),\label{bands}
\end{equation}
and let \(\mu_\omega\) be the spectral measure of \(\delta_0\), with \(\EE\mu_\omega(dE)=\rho_\lambda(E)\,dE\). For this bound assume the fixed-window current and heat estimates of Ref.~\cite{Transport}, Supplement SP2, Eqs.~(1) and (34), and SP3, Eqs.~(33) and (37), with the finite-matrix inputs in SP6. We use both estimates for every real smooth filter supported compactly in \(J\) at the same fixed \(\lambda\) below both thresholds.

For real \(g\in C_c^\infty(J)\), the unnormalized position law of \(U_tg(H)\delta_0\) on the scale \(x/\sqrt t\) converges in mean absolute error against bounded continuous functions to a mixture of centered Gaussians with covariance \(2D_\lambda(E)\mathrm{Id}_{\RR^3}\) and weights \(g^2\,d\mu_\omega\). Write \(b_\lambda\) for the one-coordinate current limit of SP2. The two calculations agree because \(D_\lambda=b_\lambda/(\pi\rho_\lambda)\). Thus for \(Z_g=R_g^2/t\),
\begin{align}
 A_g&=6\int_J g^2D_\lambda\dmu,\nonumber\\
 \lim_{t\to\infty}\EE Z_g(t)&=6\int_J g^2 b_\lambda\,dE/\pi=\EE A_g .\label{matching}
\end{align}
Truncate the squared radius at a fixed height. Its expected excess converges to the corresponding excess of the mixture by Eq.~\eqref{matching}. Sending the height to infinity proves \(Z_g(t)\to A_g\) in \(L^1(\PP)\).

Gao~\cite{Gao}, Theorem~1, also obtains this filtered moment limit, including finite coherent sums of filtered sites. Using the output energy measure \(\nu_t^\omega\) of Eq.~\eqref{output-def}, the commutator bound in Appendix~\ref{app:duration} gives
\begin{equation}
 \left|\sqrt{Z_g(t)}-\sqrt{\int g^2\,d\nu_t^\omega}\right|\le C_g/\sqrt t .
\end{equation}
The checkerboard sign relates \(H_\omega\) to \(-H_{-\omega}\). Symmetry of the disorder law and time reversal therefore give the same estimate and moment limit on \(-J\), with \(D_\lambda\) extended by reflection. Exhaust the two bands with smooth cutoffs, taking the time limit first. Then
\begin{align}
 A_\omega&=6\int_L D_\lambda\dmu\in(0,\infty)\quad\text{a.s.},\nonumber\\
 \EE\big[(A_\omega-Z_\omega(t))_+\big]&\longrightarrow0 .\label{deficit}
\end{align}
Part~I, Secs.~1--2 of the Supplement prove the coefficient match and the cutoff limit. Other energies may add to the slope. In the cubic random-sign model, Hokanson~\cite{R}, Theorems~1.5 and 13.3, uses a filtered fourth moment to control spatial tails; Eq.~\eqref{matching} uses the first moment of \(Z_g\) for the box distribution.

\paragraph{How much escapes?} At each fixed positive coupling with a.c. spectrum, the origin has positive a.c. weight~\cite{JL}. Outside every fixed ball the liminf of the mass is at least this weight. At the weak couplings of Theorem~\ref{th:main}, a pure point edge interval~\cite[Corollary~1.2]{S} also gives the source positive pure point weight \(w_{\rm pp}\). This component has uniformly small spatial tails, so \(\limsup_{t\to\infty}S_\omega(t;c,C)\le1-w_{\rm pp}<1\) almost surely (Supplement, Part~I, Sec.~4).

\paragraph{The full limit and open questions.} With positive a.c. weight at the source, volume counting gives a lower scale \(T^{2/d}\) for the second moment on a positive fraction of every sufficiently long interval of length \(T\)~\cite{Guarneri,Last}. Bassett's Theorem~II~\cite{B} gave \(M_\omega(t)=o(t^2)\) almost surely, which Theorem~\ref{th:upper} sharpens to a linear mean upper bound and \(M_\omega(t)=o_\omega(t\log^{3+\epsilon}(2+t))\) for every fixed \(\lambda>0\) in \(d\ge3\). In three dimensions the earlier trace result~\cite{Current}, Sec.~III, Eq.~(Va1), controls the disorder mean, while the relative site weights of Ref.~\cite{Directional}, Sec.~I, Theorem~C, identify spectral type.

The Supplement, Part~I, Secs.~4--7, separates the spatial and temporal issues: for example, an all-energy fourth moment of order \(t^2\) in the disorder mean coupled with the summable errors in Supplement, Part~I, Eq.~(S30), would yield convergence at every late time in one sample. Taken together, Theorems~\ref{th:main} and~\ref{th:upper} (Corollary~\ref{cor:joint}) settle finiteness and strict positivity of any sample limit at weak disorder in \(d\ge3\), while Theorem~\ref{th:nonconc} shows in \(d=3\) that under the minimal local output laws no single deterministic center can capture \(Z_\omega(t)\) at late times. Existence of the full single-sample diffusion slope in Simon's Problem~3 remains open, crystallized at fixed weak disorder into two concrete tests: whether \(\mathcal A_F(s)\) is Cauchy in probability as \(s\downarrow0\) (Proposition~\ref{prop:column}), and whether separated all-time excursions recur with positive probability in Eq.~\eqref{double-div} (Proposition~\ref{prop:recurrence}).

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25895598/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25895598}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}
\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{The one-site scattering formula}\label{app:scatter}

\paragraph{Spectral projections.} Sum the site spectral measures with strictly positive summable weights to obtain a finite maximal measure \(\xi_\omega\). Its singular part is carried by the Lebesgue-null set where the symmetric density is infinite, by differentiation of measures. This set can be chosen jointly measurable in sample and energy by taking radii \(2^{-k}\). Its complement represents \(P\) by Borel functional calculus in each sample. Thus \(Q\) preserves Eq.~\eqref{space} and the events in Eq.~\eqref{events} are measurable; strong convergence can be checked on the site basis.

\paragraph{Boundary multiplier.} Use inner products linear in the second argument. For \(\eta>0\) put
\begin{equation}
 A_\eta=\eta\int_0^\infty e^{-\eta t}e^{itH}e^{-itH'}\,dt .
\end{equation}
Duhamel's formula and the spectral resolution of \(H\) give
\begin{align}
 A_\eta\delta_0&=\delta_0-i\beta\!\int_0^\infty e^{-\eta s}e^{isH}\delta_y
 \langle\delta_y,U'_s\delta_0\rangle\,ds\nonumber\\
 &=\delta_0-\beta\,G'_{y0}(H+i\eta)\delta_y .\label{abel}
\end{align}
Indeed the scalar transform at energy \(E\) is \(-iG'_{y0}(E+i\eta)\). By completeness the reverse wave operator on \(P\HH\) is \(W^*\)~\cite{K}. Thus \(A_\eta^*Q\to W^*Q\) strongly. By duality \(QA_\eta\delta_0\) converges weakly to \(QW\delta_0=WQ'\delta_0\). Projecting only the output keeps all of \(\delta_0\) on the primed side in Eq.~\eqref{abel}.

In the spectral measure of \(Q\delta_y\), the \(L^2\) norm of \(G'_{y0}(\cdot+i\eta)\) is at most \(2/|\beta|\) since \(\|A_\eta\|\le1\). The measure is finite and a.c. Almost everywhere convergence to \(\gamma\), together with this bound, gives weak \(L^2\) convergence: use uniform integrability against bounded functions and then density. This proves Eq.~\eqref{rankone}, including the domain assertion for \(\gamma(H)\). The detector comparison uses the strong wave limit on \(P'\HH\) at the individual times \(t_n\).

\paragraph{Nonvanishing.} By polarization, \(G'_{y0}\) is a linear combination of diagonal Herglotz functions. Their Cayley transforms express it as a quotient of bounded analytic functions in the upper half-plane. For \(r=|y|_1\), the coefficient of \(z^{-r-1}\) in its expansion at infinity is \(-\langle\delta_y,(H')^r\delta_0\rangle\). All shortest paths have sign \((-1)^r\), so the numerator is not identically zero. After mapping to the disk, Fatou's boundary theorem gives nontangential limits almost everywhere. For each nonzero bounded factor, move a nonzero interior value to the center and scale the supremum to one. Jensen's formula bounds the circle averages of minus its log modulus; Fatou's lemma excludes boundary zeros on a set of positive measure. This applies to numerator and denominator, as in Ref.~\cite{S}, Sec.~9.2, p.~89.

\section{Time spent near the origin}\label{app:duration}

Choose \(0\le g\le1\) as in Sec.~\ref{sec:inputs}. Its launch mass \(w_\omega=\|g(H)\delta_0\|^2\) is positive almost surely by Ref.~\cite{JL} and Eq.~\eqref{window}, or by Proposition~\ref{th:transfer} with the constant mask on \(\{g\ne0\}\). As \(\|[X_j,H]\|\le2\), Fourier inversion gives a uniform bound
\begin{equation}
 \left(\sum_j\|[X_j,g(H)]\|^2\right)^{1/2}
 \le C_g=2\sqrt d\int |s\widehat g(s)|\,ds ,\label{comm}
\end{equation}
where \(g(E)=\int\widehat g(s)e^{-isE}\,ds\). Moving \(g(H)\) past \(X_j\) now gives \(R_g(t)\le\sqrt{M_\omega(t)}+C_g\). On the event in Eq.~\eqref{duration} the filtered mass outside \(|x|\le u\sqrt{2T}\), for fixed \(u>0\), is at most
\begin{equation}
 \frac{2t r(t)+2C_g^2}{2Tu^2}=o(1)\qquad(T\le t\le 2T).
\end{equation}
Denote the sample fraction of such times by \(F_T\). Integrating the remaining mass and enlarging the time interval to \([0,2T]\) gives
\begin{equation}
 \EE[w_\omega F_T]\le 2\EE[w_\omega]\,
 \bar\mu^{\rm Ces}_{2T}(|x|\le u\sqrt{2T})+o(1),
\end{equation}
where \(\bar\mu^{\rm Ces}\) is the time and disorder average normalized by \(\EE w_\omega\). Take first the upper limit in \(T\), then \(u\downarrow0\). Equation~(1.9) of Ref.~\cite{G} with inner cutoff \(2u\) makes the bound vanish. Finally \(\EE F_T\le\PP(w_\omega<\delta)+\delta^{-1}\EE[w_\omega F_T]\). Letting \(\delta\downarrow0\) after the time limit proves Eq.~\eqref{duration}.

\bibliography{assets/References}
\end{document}